\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}

\newcommand{\ZZ}{\mathbb Z}
\title[The field with four elements]{The field with four elements:\\ colour and isospin from the tetrahedron}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
The two colours of a chessboard, i.e., even and odd, are a field with two elements. The points of the crystal of the $24$-cell are of four kinds. Here we show that the four kinds are the field $\mathbb F_4$, that this is the only commutative arithmetic that the crystal can see, and that two neighbours are different because a unit is not zero. The sum and the product give the rotations of the tetrahedron, and the square gives the ones of the cube. The functions on the six links of the field with zero sum form a space of dimension five, that is $3+2$. The three come from the characters of the sum and the two from the ones of the product, and only for four elements these characters, with the constant one, are as many as the links. If we also allow the inverse, there is a fifth point at infinity, the group is the one of the icosahedron, and the five dimensions become a single irreducible object. To choose one point means to choose one of the five cubes in a dodecahedron, and the object divides in $3+2$. Finally we consider the shortest roads from the identity to the mirror of a link that respect the rotations of the tetrahedron, and we assume that a road has no arrow, i.e., that it does not change if we exchange the two ends of the link. Such roads do not exist with real numbers. With complex numbers they are four. If we also assume that the volume is preserved they are one circle for each link, and they generate the group $S(U(3)\times U(2))$ of the Standard Model. Two of the three conditions of a companion work are now consequences, and the volume remains an assumption. If instead the road has an arrow, the group is $SO(5)$. In a companion work the absence of the arrow and the volume follow from the chirality of matter and from the anomalies. The honest counterpart is that we also assume that matter carries the functions on the links and that a link can be travelled with continuity. The icosahedron is not a symmetry of the crystal, and there is no new number to compare with the experiments.
\end{abstract}
\maketitle

\section{Introduction and motivations}
Everybody knows that odd plus odd is even, and that odd times odd is odd. We can forget the numbers and keep only the two words, and the sums and the products still make sense. A chessboard is the picture of this fact. A step to a neighbouring square is an odd number, i.e., it is not zero, and therefore it changes the colour. In this work we do the same in dimension four. The squares become the points of a crystal, and the colours are not two but four. \emph{Can we also sum and multiply the four colours?}

The crystal is the one of the $24$-cell. In \cite{C23} we proved that its points are of four kinds in exactly one way, if neighbours must be different. The kinds are the vertices of a tetrahedron, and the six classes of links are its edges. We defined two spaces, $C$ from the vertices and $W$ from the pairs of opposite edges, of dimensions $3$ and $2$. Then we assumed a rule with three conditions, and we found the group of the strong, weak and electromagnetic forces, in the form
\begin{equation}\label{G} S(U(3)\times U(2))=\bigl(SU(3)\times SU(2)\times U(1)\bigr)/\ZZ_6 . \end{equation}
Two things were not satisfactory. The spaces were two, and they were put together by hand. And the rule was a list. Here we look for a simpler reason, and we find that three Platonic solids and one field speak of the same object. The list becomes shorter but it does not disappear. We derive two of its conditions from the shortest road between the identity and a mirror, and we still assume that this road has no arrow and that it preserves the volume. Table \ref{tab:syn} contains the result.

\begin{table}[ht]\centering\footnotesize
\begin{tabular}{@{}llll@{}}\toprule
solid & tetrahedron & cube & icosahedron\\\midrule
rotations & $A_4$, order $12$ & $S_4$, order $24$ & $A_5$, order $60$\\
points & $\mathbb F_4$ & $\mathbb F_4$ & $\mathbb F_4$ and $\infty$\\
operations & sum, product & also the square & sum, product, inverse\\
maps & $az+b$ & $az+b$, $az^2+b$ & $(az+b)/(cz+d)$\\
the space $V$ & $3+2$ & $3+2$ & $5$, irreducible\\
roads without arrow & four, two keep the volume & the same four & two, the volume changes\\
their group & $S(U(3)\times U(2))$ & $S(U(3)\times U(2))$ & $U(5)$\\
in the crystal & yes & yes & \textbf{no}\\\bottomrule
\end{tabular}
\caption{\emph{Synoptic table. One field and three solids. The group in the first two columns is the one of the roads that keep the volume. The roads with an arrow are in Proposition \ref{prop:arrow}.}}\label{tab:syn}
\end{table}

\emph{What was known.} The arithmetic of the Hurwitz quaternions is classical \cite{Vo}. Davis and Occhipinti \cite{DO} use the quotient of this ring by $2$, that has $16$ elements and whose invertible elements form the group $A_4$. The isomorphism between $SL(2,\mathbb F_4)$ and the rotations of the icosahedron is classical too, and the ring of the icosians is explained by Baez \cite{BE}. That five levels remain together in an icosahedral environment and split in $3+2$ in a cubic one is well known in the physics of crystals, where the method is due to Bethe \cite{Be}. Lo and Judd \cite{LJ} studied the permutations that act on the same five states and are not rotations. In particle physics, Wilson \cite{Wi1} observed that the representation of dimension five of the icosahedral group gives a map into $SU(5)$ and may be related to the model of \cite{GG}, that it becomes $2+3$ when the group is reduced to the tetrahedral one, and that the tetrahedral subgroup is found by fixing one of the five cubes in the dodecahedron. There the continuous groups come from the group algebra, and not from the exchanges. The same author \cite{Wi2} used the unitary matrices over $\mathbb F_4$ as finite analogues of the gauge groups. In the models of \cite{ES} the group $A_5$ acts on the families, while here it acts on an internal index.

\emph{What we add.} We add the connection with the crystal, the count of the characters, the dodecahedron as a dictionary, and the theorem on the shortest roads. We did not find them in the literature, but our search was not systematic. The proofs are elementary. In Sec.~2 we find the field, and in Sec.~3 the colour and the isospin. Sec.~4 is about the icosahedron, and Sec.~5 about the roads. Sec.~6 contains the accounts.

\section{The field in the crystal}
We identify $\RR^4$ with the quaternions. The \emph{Hurwitz ring} $\mathcal H$ contains the quaternions whose four components are all integers or all half-integers. The norm is $|x|^2=x\bar x$, and the elements of norm one, i.e., the \emph{units}, are $24$. They are the vertices of a $24$-cell, and up to the sign they are the $12$ rotations of a tetrahedron. We set $\omega=\frac12(-1+i+j+k)$, so that $\omega^3=1$. The crystal $\Lambda$ is the set of the integer vectors with even sum. Two points are \emph{linked} if their distance is $\sqrt2$. Two points are of the same \emph{kind} if the components of their difference are all even or all odd. By \cite[Thm.~1]{C23} this is the only way to have four kinds with linked points always different.

\begin{thm}[the only arithmetic]\label{thm:field}
\textup{(i)} The crystal is an ideal of the Hurwitz ring, i.e., $\Lambda=(1+i)\mathcal H=\mathcal H(1+i)$, and the quotient $\mathcal H/\Lambda$ is the field $\mathbb F_4=\{0,1,\omega,\omega^2\}$, where $1+1=0$ and $\omega^2=\omega+1$.

\textup{(ii)} If $I\neq\mathcal H$ is a two-sided ideal and the ring $\mathcal H/I$ is commutative, then $I=\Lambda$.

\textup{(iii)} For $x\in\Lambda$ let $\kappa(x)\in\mathbb F_4$ be the class of $(1+i)^{-1}x$. Two points have the same kind if and only if they have the same $\kappa$, and $\kappa(x+y)=\kappa(x)+\kappa(y)$. If $x$ and $y$ are linked, then $\kappa(x)-\kappa(y)$ is the class of a unit, and it is not zero.
\end{thm}
\begin{proof}
(i) If the components are half-integers, the norm is a quarter of a sum of four odd squares, that is $4$ modulo $8$, hence it is odd. If they are integers, the norm has the parity of their sum. Thus $\Lambda$ is the set of the elements of even norm. The norm is multiplicative, hence $(1+i)\mathcal H$ and $\mathcal H(1+i)$ are contained in $\Lambda$. All of them have index $4$ in $\mathcal H$, and they coincide. In the quotient a product of two elements different from zero has odd norm, hence it is not zero. A finite ring without divisors of zero is a field, and with four elements it is $\mathbb F_4$. The unit $\omega$ gives an element with $\omega^2+\omega+1=0$, and $-1=1$ because $2\in\Lambda$.

(ii) If the quotient is commutative, $I$ contains
\begin{equation}\label{comm} i\omega-\omega i=k-j=(1+i)k , \end{equation}
and since $k$ is a unit it contains $1+i$ and the whole $\Lambda$. By (i) there is nothing between $\Lambda$ and $\mathcal H$.

(iii) The map $\kappa$ is additive. It is zero on $(1+i)\Lambda=(1+i)^2\mathcal H=2i\mathcal H=2\mathcal H$, i.e., on the integer vectors with components all even or all odd. A vector of norm two in $\Lambda$ is $(1+i)u$ with $|u|=1$, and the units have odd norm.
\end{proof}

The field $\mathbb F_4$ and the exceptional group $F_4$ have only the name in common. The statement (ii) says that we did not choose the field. A similar statement, for the ring generated by the group of the tetrahedron, is in \cite{C29}, where the other solids are also considered. \emph{If the numbers of the tetrahedron have to commute, there are exactly four of them.} If we divide $\mathcal H$ by an odd prime $p$ we find instead the matrices $2\times2$ over $\mathbb F_p$, as it is well known, and they do not commute.

The units are distributed in the three classes $1,\omega,\omega^2$, eight in each. The class $1$ is $\{\pm1,\pm i,\pm j,\pm k\}$. Therefore the $24$ neighbours of a point are divided in three frames of eight, and in our series the three frames are the three families \cite{C9,C12}. In the new language \emph{the families are the three numbers of the field that are not zero}.

\begin{prop}[sum, product, square]\label{prop:sym}
The symmetries of the crystal act on the four numbers with the maps $z\mapsto az+b$ and $z\mapsto az^2+b$, with $a\neq0$. The translations give the sums $z+b$, the products by units give $az$, and the conjugation of quaternions gives $z^2$. The mirror that exchanges the linked points $0$ and $(1+i)u$ is
\begin{equation}\label{mir} z\longmapsto u+u^2z^2 . \end{equation}
The maps $az+b$ are the $12$ even permutations, i.e., the rotations of the tetrahedron of the kinds. All together they are the $24$ permutations, i.e., the rotations of the cube whose diagonals are the four kinds.
\end{prop}
\begin{proof}
We write the points as $(1+i)y$ with $y\in\mathcal H$. The sums and the products are clear. The conjugation preserves $\Lambda$, it fixes $0$ and $1$ and it exchanges $\omega$ and $\bar\omega=\omega^2$, as the square does. The mirror is $y\mapsto u-u\bar yu$, because this map is an isometry that sends $0$ to $u$ and $u$ to $0$, and fixes the vectors $y=\frac12u+v$ with $v\perp u$. In the field it is \eqref{mir}, since $-1=1$. The $12+12$ maps are all different. The sum $z+b$ exchanges two pairs, the product by $\omega$ is a cycle of three numbers, and both are even. The square is one exchange, and it is odd. The symmetries of the crystal give all the $24$ permutations, and they are the rotations of the cube \cite[Thm.~1 and 3]{C23}.
\end{proof}

Here four is a boundary. For a field with $q=p^f$ elements the maps $az^{p^m}+b$ are $q(q-1)f$, and they are all the permutations only if $(q-2)!=f$. Since $f\leq\log_2q$, this happens only for $q=2,3,4$. \emph{The field with four elements is the last one where every permutation is made of sums, products and powers.} It follows that any four objects can receive these operations, and that the permutations do not see which kind is $0$ and which is $1$. The two names depend on the origin and on a unit. What comes from the crystal is the product of Theorem \ref{thm:field}.

\section{Colour from the sum, isospin from the product}
A link is a pair $\{x,y\}$ of different numbers of $\mathbb F_4$. There are six links. Since $0+1+\omega+\omega^2=0$, \emph{two links without common points have the same sum $x+y$}. We call them opposite. Let $V$ be the space of the complex functions on the six links with zero sum, of dimension five.

We recall that a character is a map to the complex numbers of modulus one that respects an operation. For the sum the characters different from one are $\chi_a(z)=(-1)^{\mathrm{Tr}(az)}$, with $a\neq0$ and $\mathrm{Tr}(z)=z+z^2\in\{0,1\}$. On $(0,1,\omega,\omega^2)$ they take the values $(+,+,-,-)$, $(+,-,-,+)$ and $(+,-,+,-)$. For the product they are $\psi$ and $\bar\psi$, with $\psi(\omega)=e^{2\pi i/3}$.

\begin{thm}[characters and links]\label{thm:char}
\textup{(i)} The functions of $V$ that change sign when each link is replaced with the opposite one form a space $C$ of dimension three, with the basis
\begin{equation}\label{C} c_a\{x,y\}=\chi_a(x)+\chi_a(y),\qquad a=1,\omega,\omega^2 . \end{equation}
The functions of $V$ that do not change form a space $W$ of dimension two, with the basis
\begin{equation}\label{W} \psi(x+y),\qquad\bar\psi(x+y) . \end{equation}

\textup{(ii)} Each exchange of two numbers acts on $V$ with determinant $+1$.

\textup{(iii)} In a field with $q$ elements, the characters of the sum different from one and all the characters of the product are together as many as the links if and only if $q=4$.
\end{thm}
\begin{proof}
(i) Each $\chi_a$ has two values $+1$ and two values $-1$. Hence $c_a$ is $2$ on a link, $-2$ on the opposite one and zero on the others. The three supports are disjoint, and we have a basis of the odd functions. An even function depends only on $x+y$, that takes the three values different from zero. The functions on them with zero sum have the basis $\psi,\bar\psi$.

(ii) The exchange of $x$ and $y$ reverses only the functions that are opposite on $\{x,z\}$ and $\{y,z\}$ for each of the other two numbers $z$ and are zero on the other links. They form a plane.

(iii) The links are $\frac12q(q-1)$, and the characters are $(q-1)+(q-1)$.
\end{proof}

If $g$ is a function on the four numbers with zero sum, the function $g(x)+g(y)$ is odd. So $C$ is the space with the same name in \cite{C23}, and also $W$ is the same, because the values of $x+y$ are the three pairings. We used $C$ for the colour and $W$ for the weak isospin. Then we can say that \emph{the colour is what the sum sees, the isospin is what the product sees, and the links of the field have a place for both and for nothing else, except the constants}. In \cite{C23} the sum $C\oplus W$ was a decision. Now $V$ is one space, and the exchange of the opposite links divides it.

\section{The third solid}
With the four operations we can also divide. The inverse sends $0$ to a new point $\infty$. The \emph{projective line} is $X=\mathbb F_4\cup\{\infty\}$, and it has five points. The maps $z\mapsto(az+b)/(cz+d)$ with $ad-bc=1$ form the group $SL(2,\mathbb F_4)$, of order $60$. They are the even permutations of the five points, i.e., the group $A_5$ of the rotations of the icosahedron, or of the dodecahedron, that has the same rotations. The ones that fix $\infty$ have $c=0$, and they are the $12$ maps of the tetrahedron.

\begin{thm}[five points]\label{thm:five}
Let $\hat V$ be the space of the functions on the ten pairs of points of $X$ whose sum over the four pairs that contain a given point is zero, for each of the five points.

\textup{(i)} The restriction to the six links of $\mathbb F_4$ is an isomorphism from $\hat V$ to $V$, and it commutes with all the permutations that fix $\infty$.

\textup{(ii)} Under the $60$ rotations of the icosahedron $\hat V$ is irreducible.

\textup{(iii)} $\hat V$ is the only irreducible representation of the $120$ permutations of $X$ whose restriction to the permutations of $\mathbb F_4$ is $C\oplus W$.
\end{thm}
\begin{proof}
(i) Let $f$ be a function on the six links, and let us look for its extension. The condition in $x\in\mathbb F_4$ gives $f\{\infty,x\}=-\sum_yf\{x,y\}$. The condition in $\infty$ is then that the sum of all these numbers is zero, and it is twice the sum of $f$ on the six links. Hence $f$ can be extended if and only if it is in $V$, and in one way.

(ii) The map from the functions on the pairs to the functions on the points is onto, because $\frac12(\{x,y\}+\{x,z\}-\{y,z\})$ has sum one in $x$ and zero elsewhere. Thus the character of $\hat V$ is the number of the fixed pairs minus the number of the fixed points. In $A_5$ we have one identity, $15$ double exchanges, $20$ cycles of three points and $24$ of five, with the values $10-5=5$, $2-1=1$, $1-2=-1$ and $0$. The mean of the squares is $(25+15+20)/60=1$.

(iii) The irreducible representations of the permutations of five objects have dimensions $1,1,4,4,5,5,6$. The two of dimension five are $\hat V$ and its product with the sign. By (i) the first one gives $C\oplus W$. In the second one an exchange has trace $-1$ on the part of dimension three, while on $C$ it is $+1$.
\end{proof}

So the space with $3+2$ dimensions is a single object for the icosahedron, and it divides when one of the five points is chosen. Also the zero sum has a meaning, i.e., it is the condition in $\infty$. We must say what is general and what is special. The statement (i) is valid for the pairs of $n$ and of $n-1$ objects, for every $n$, and it is a known rule for the permutations. Hence the irreducibility alone does not select the number four. What is special here is that the five points are the projective line of the field, and that the even permutations are the rotations of a solid. This solid can be drawn.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.86,line join=round,line cap=round]
\draw[gray!35] (1.980,1.657)--(1.834,0.538);\draw[gray!35] (1.980,-1.212)--(1.834,0.538);\draw[gray!35] (1.980,-1.212)--(0.377,-2.073);\draw[gray!35] (1.980,-1.212)--(2.217,-1.175);\draw[gray!35] (-0.760,2.013)--(0.140,0.758);\draw[gray!35] (-0.760,-0.855)--(0.377,-2.073);\draw[gray!35] (-0.760,-0.855)--(0.140,0.758);\draw[gray!35] (-0.760,-0.855)--(-2.217,-0.598);\draw[violet!80!black,line width=2pt] (0.377,2.569)--(-0.377,2.073);\draw[violet!80!black,line width=2pt,dash pattern=on 5pt off 4pt] (2.217,0.598)--(2.217,-1.175);\draw[violet!35,line width=2.4pt,dash pattern=on 0pt off 4pt] (1.834,0.538)--(0.140,0.758);\draw[violet!35,line width=2pt] (0.377,-2.073)--(-0.377,-2.569);\draw[violet!80!black,line width=2pt,dash pattern=on 5pt off 4pt] (-2.217,1.175)--(-2.217,-0.598);\draw[violet!80!black,line width=2.4pt,dash pattern=on 0pt off 4pt] (-0.140,-0.758)--(-1.834,-0.538);\draw[teal!70!black,line width=.9pt] (1.980,1.657)--(1.980,-1.212);\draw[teal!70!black,line width=.9pt] (1.980,1.657)--(0.760,0.855);\draw[teal!70!black,line width=.9pt] (1.980,1.657)--(-0.760,2.013);\draw[teal!70!black,line width=.9pt] (1.980,-1.212)--(0.760,-2.013);\draw[teal!70!black,line width=.9pt,opacity=.35] (1.980,-1.212)--(-0.760,-0.855);\draw[teal!70!black,line width=.9pt] (0.760,0.855)--(0.760,-2.013);\draw[teal!70!black,line width=.9pt] (0.760,0.855)--(-1.980,1.212);\draw[teal!70!black,line width=.9pt] (0.760,-2.013)--(-1.980,-1.657);\draw[teal!70!black,line width=.9pt,opacity=.35] (-0.760,2.013)--(-0.760,-0.855);\draw[teal!70!black,line width=.9pt] (-0.760,2.013)--(-1.980,1.212);\draw[teal!70!black,line width=.9pt,opacity=.35] (-0.760,-0.855)--(-1.980,-1.657);\draw[teal!70!black,line width=.9pt] (-1.980,1.212)--(-1.980,-1.657);\draw[blue!75!black,line width=1.5pt,opacity=.75] (1.980,1.657)--(-1.980,-1.657);\draw[red!80!black,line width=1.5pt,opacity=.75] (0.760,-2.013)--(-0.760,2.013);\draw[green!50!black,line width=1.5pt,opacity=.75] (-0.760,-0.855)--(0.760,0.855);\draw[orange!90!black,line width=1.5pt,opacity=.75] (-1.980,1.212)--(1.980,-1.212);\draw[black!75,line width=.8pt] (1.980,1.657)--(0.377,2.569);\draw[black!75,line width=.8pt] (1.980,1.657)--(2.217,0.598);\draw[black!75,line width=.8pt] (0.760,0.855)--(2.217,0.598);\draw[black!75,line width=.8pt] (0.760,0.855)--(-0.140,-0.758);\draw[black!75,line width=.8pt] (0.760,0.855)--(-0.377,2.073);\draw[black!75,line width=.8pt] (0.760,-2.013)--(-0.140,-0.758);\draw[black!75,line width=.8pt] (0.760,-2.013)--(2.217,-1.175);\draw[black!75,line width=.8pt] (0.760,-2.013)--(-0.377,-2.569);\draw[black!75,line width=.8pt] (-0.760,2.013)--(0.377,2.569);\draw[black!75,line width=.8pt] (-0.760,2.013)--(-2.217,1.175);\draw[black!75,line width=.8pt] (-1.980,1.212)--(-2.217,1.175);\draw[black!75,line width=.8pt] (-1.980,1.212)--(-0.377,2.073);\draw[black!75,line width=.8pt] (-1.980,1.212)--(-1.834,-0.538);\draw[black!75,line width=.8pt] (-1.980,-1.657)--(-0.377,-2.569);\draw[black!75,line width=.8pt] (-1.980,-1.657)--(-2.217,-0.598);\draw[black!75,line width=.8pt] (-1.980,-1.657)--(-1.834,-0.538);\shade[ball color=blue!75!black] (1.980,1.657) circle(.13);\node[font=\small,text=blue!75!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (2.234,1.868) {$0$};\shade[ball color=orange!90!black] (1.980,-1.212) circle(.13);\node[font=\small,text=orange!90!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (2.262,-1.384) {$\omega^2$};\shade[ball color=green!50!black] (0.760,0.855) circle(.13);\node[font=\small,text=green!50!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (0.979,1.102) {$\omega$};\shade[ball color=red!80!black] (0.760,-2.013) circle(.13);\node[font=\small,text=red!80!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (0.877,-2.322) {$1$};\shade[ball color=red!80!black] (-0.760,2.013) circle(.13);\node[font=\small,text=red!80!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (-0.877,2.322) {$1$};\shade[ball color=green!50!black] (-0.760,-0.855) circle(.13);\node[font=\small,text=green!50!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (-0.979,-1.102) {$\omega$};\shade[ball color=orange!90!black] (-1.980,1.212) circle(.13);\node[font=\small,text=orange!90!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (-2.262,1.384) {$\omega^2$};\shade[ball color=blue!75!black] (-1.980,-1.657) circle(.13);\node[font=\small,text=blue!75!black,fill=white,fill opacity=.75,text opacity=1,inner sep=.8pt] at (-2.234,-1.868) {$0$};\fill[violet!80!black] (0.377,2.569) circle(.075);\fill[violet!80!black] (2.217,0.598) circle(.075);\fill[violet!35] (1.834,0.538) circle(.075);\fill[violet!35] (0.377,-2.073) circle(.075);\fill[violet!80!black] (-2.217,1.175) circle(.075);\fill[violet!80!black] (-0.140,-0.758) circle(.075);\fill[violet!80!black] (-0.377,2.073) circle(.075);\fill[violet!80!black] (2.217,-1.175) circle(.075);\fill[violet!35] (0.140,0.758) circle(.075);\fill[violet!80!black] (-0.377,-2.569) circle(.075);\fill[violet!80!black] (-2.217,-0.598) circle(.075);\fill[violet!80!black] (-1.834,-0.538) circle(.075);
\draw[gray!60,densely dash dot] (7.000,2.450)--(5.300,-1.750);\draw[gray!60,densely dash dot] (7.000,2.450)--(8.500,-1.750);\draw[gray!60,densely dash dot] (7.000,2.450)--(7.350,-0.550);\draw[gray!60,densely dash dot] (7.000,2.450)--(6.800,0.750);\draw[violet!80!black,line width=2pt] (5.300,-1.750)--(8.500,-1.750);\draw[violet!80!black,line width=2pt,dash pattern=on 5pt off 4pt] (5.300,-1.750)--(7.350,-0.550);\draw[violet!80!black,line width=2.4pt,dash pattern=on 0pt off 4pt] (5.300,-1.750)--(6.800,0.750);\draw[violet!80!black,line width=2.4pt,dash pattern=on 0pt off 4pt] (8.500,-1.750)--(7.350,-0.550);\draw[violet!80!black,line width=2pt,dash pattern=on 5pt off 4pt] (8.500,-1.750)--(6.800,0.750);\draw[violet!80!black,line width=2pt] (7.350,-0.550)--(6.800,0.750);\shade[ball color=blue!75!black] (5.300,-1.750) circle(.16);\shade[ball color=red!80!black] (8.500,-1.750) circle(.16);\shade[ball color=green!50!black] (7.350,-0.550) circle(.16);\shade[ball color=orange!90!black] (6.800,0.750) circle(.16);\node[below left,font=\small,text=blue!75!black,inner sep=5pt] at (5.300,-1.750) {$0$};\node[below right,font=\small,text=red!80!black,inner sep=5pt] at (8.500,-1.750) {$1$};\node[below=2pt,font=\small,text=green!50!black,inner sep=5pt] at (7.350,-0.550) {$\omega$};\node[left=2pt,font=\small,text=orange!90!black,inner sep=5pt] at (6.800,0.750) {$\omega^2$};\shade[ball color=teal] (7.000,2.450) circle(.16);\node[right=4pt,font=\small,text=teal!70!black] at (7.000,2.450) {$\infty$, the cube};\draw[violet!80!black,line width=2pt] (8.45,1.35)--(9.10,1.35) node[right,font=\small,black] {$x+y=1$};\draw[violet!80!black,line width=2pt,dash pattern=on 5pt off 4pt] (8.45,0.85)--(9.10,0.85) node[right,font=\small,black] {$x+y=\omega$};\draw[violet!80!black,line width=2.4pt,dash pattern=on 0pt off 4pt] (8.45,0.35)--(9.10,0.35) node[right,font=\small,black] {$x+y=\omega^2$};\end{tikzpicture}
\caption{\emph{On the left, the dodecahedron and one of its five cubes. The eight vertices of the cube are the four numbers, with two opposite vertices for each number. The other twelve vertices (violet) are the six links, again with two opposite vertices for each. They are the ends of six edges, and the ends of an edge are opposite links. On the right, the projective line. The styles are the sums $x+y$, i.e., the axes of the cube.}}\label{fig:dod}
\end{figure}

\begin{thm}[the dictionary of the dodecahedron]\label{thm:dod}
Let a regular dodecahedron with centre in the origin of $\RR^3$ be given. The points of $X$ are its five inscribed cubes, and the pairs of points are the ten diagonals between opposite vertices, where a diagonal is the pair of the cubes that contain it. If we choose a cube as $\infty$:

\textup{(i)} its four diagonals are the four numbers of $\mathbb F_4$, and the six other diagonals are the links. The vertices outside the cube are the ends of six edges of the dodecahedron, and the two ends of an edge belong to opposite links;

\textup{(ii)} the real functions of $\hat V$ are the quadratic forms on $\RR^3$ with zero trace, evaluated on the ten diagonals. In the axes of the chosen cube, the diagonal forms are the real part of $W$, and the forms with zero diagonal are the real part of $C$.
\end{thm}
\begin{proof}
(i) We take the vertices $(\pm1,\pm1,\pm1)$ and the cyclic permutations of $(0,\pm\varphi^{-1},\pm\varphi)$, where $\varphi=\frac12(1+\sqrt5)$. That the rotations give the even permutations of the five cubes is classical. Each of the $20$ vertices is in two cubes. Two cubes cannot share two diagonals, because two diagonals determine a cube. The ten diagonals then give ten different pairs of cubes, i.e., all of them. The four pairs that contain $\infty$ are the diagonals of the chosen cube. The $12$ other vertices are the ends of the six edges parallel to the axes, e.g., $v=(0,\varphi^{-1},\varphi)$ and $v'=(0,-\varphi^{-1},\varphi)$. The half turn around the first axis sends $v$ to $-v$ and $v'$ to $-v'$. It acts on the four numbers as a double exchange, that keeps only two links, one opposite to the other. Hence they are the links of $v$ and $v'$.

(ii) Let $q$ be a form with zero trace. The sum of $q$ on the four diagonals of a cube is a multiple of the trace, hence it is zero, and $q$ gives an element of $\hat V$. This map commutes with the $60$ rotations, and it is not zero. The two spaces have dimension five, and $\hat V$ is irreducible. Hence it is an isomorphism. The $12$ rotations that keep the chosen cube preserve the diagonal forms and the ones with zero diagonal. The spaces $C$ and $W$ have no common part for these rotations, and the dimensions are $3$ and $2$.
\end{proof}

The part (ii) is an old acquaintance. The quadratic forms with zero trace are the five states $d$ of an electron in an atom. If the surroundings of the atom have the symmetry of an icosahedron the five levels remain together \cite{LJ}, and if they are cubic the levels split in three and two \cite{Be}. \emph{The colour and the isospin divide the number five in the same way as a cubic crystal divides the $d$ states of an atom.}

\begin{rem}[the golden ratio]\label{rem:gold}
The equation of the field is $\omega^2=\omega+1$, and the one of the golden ratio is $\varphi^2=\varphi+1$. This is not an accident. The $120$ units of the icosahedron generate the ring of the icosians, that contains $\varphi$ and $\mathcal H$ \cite{BE}. The rule $\varphi\mapsto\omega$ extends to a homomorphism from the icosians onto the matrices $2\times2$ over $\mathbb F_4$, where the $120$ units give $SL(2,\mathbb F_4)$. The $24$ units of $\mathcal H$ become the matrices $\left(\begin{smallmatrix}a&b\\0&a^2\end{smallmatrix}\right)$, where $a$ is their class in the field of Theorem \ref{thm:field}. They are the matrices that fix the point $\infty$. The homomorphism is constructed in the script of Sec.~7.
\end{rem}

\emph{What does it mean, and what does it not mean?} The icosahedron is not a symmetry of the crystal. The symmetries that fix a point of the crystal are $1152$, a number that is not divisible by five, and nothing moves the point at infinity. The crystal knows only the tetrahedron and the cube, i.e., $\infty$ is chosen from the beginning. Moreover the dodecahedron and the cube agree only for the $12$ common rotations. A quarter turn of the cube carries the dodecahedron to another one with the same cube. On the forms of Theorem \ref{thm:dod} the quarter turn is not the action on $\hat V$ of a permutation of the five points. Finally, the quadratic form is not a deformation of the crystal. A translation can change the sign of a function of $C$, while a uniform deformation does not change.

\section{The shortest road to a mirror}
For a link $l=\{x,y\}$ let $s_l$ be the exchange of $x$ and $y$ on $V$, i.e., the mirror of the link, and let $l'$ be the opposite link. The only rotation of the tetrahedron that keeps $l$, except the identity, is $d_l=s_ls_{l'}$. We suppose that a link can pass from the identity to its mirror with continuity. A \emph{road} for $l$ is a family of unitary maps $e^{itA_l}$ of $V$, with $A_l$ hermitian, that begins with the identity at $t=0$ and arrives to $s_l$ at $t=\pi$. We measure the lengths in $U(V)$ with the metric given by $\mathrm{tr}A^2$, that does not change under left and right products. The length of the road is $\pi\sqrt{\mathrm{tr}A_l^2}$, and the shortest paths are of this form. We say that the six roads are \emph{symmetric} if the rotations of the tetrahedron carry them one into the other, i.e., $A_{gl}=gA_lg^{-1}$. The rotation $d_l$ exchanges the two ends of $l$, hence we are asking that the road does not change with this exchange, i.e., that it has \emph{no arrow}. This is an assumption, and in Proposition \ref{prop:arrow} we see the other possibility. Let $P^C_l$ and $P^W_l$ be the projectors on the directions of $C$ and of $W$ that are reversed by $s_l$.

\begin{thm}[the shortest roads without arrow]\label{thm:road}
\textup{(i)} With real numbers there is no symmetric road. More precisely, no continuous path of orthogonal maps of the real part of $V$ goes from the identity to $s_l$ and commutes with $d_l$.

\textup{(ii)} With complex numbers the shortest symmetric roads are exactly four, i.e., $A_l=\pm P^W_l\pm P^C_l$, with the same signs for all the links.

\textup{(iii)} Two of them preserve the volume of $V$, i.e., $A_l=\pm H_l$ with
\begin{equation}\label{H} H_l=P^W_l-P^C_l=\tfrac12\bigl(s_ls_{l'}-s_{l'}\bigr) , \end{equation}
and they generate the group $S(U(3)\times U(2))$ of $C$ and $W$. The other two generate its image under the complex conjugation of $W$, that is an isomorphic group.

\textup{(iv)} If we ask for the shortest roads that preserve the volume, but not for the symmetry, for each link they are the points of a sphere, and all together they generate $SU(5)$.
\end{thm}
\begin{proof}
The space reversed by $s_l$ is a plane $\Pi_l$, by the proof of Theorem \ref{thm:char}(ii). Let $z,t$ be the other two numbers, and let $\alpha=\{x,z\}-\{y,z\}$ and $\beta=\{x,t\}-\{y,t\}$, where a link denotes the function that is one on it and zero elsewhere. The rotation $d_l$ exchanges $x$ with $y$ and $z$ with $t$, hence $d_l\alpha=-\beta$. Then $d_l$ is $-1$ on $\alpha+\beta$, that is odd and belongs to $C$, and it is $+1$ on $\alpha-\beta$, that belongs to $W$.

(i) On $C$ the double exchange $d_l$ has the eigenvalues $1,-1,-1$, and on $W$ it is the identity. Its space with eigenvalue $-1$ is spanned by $\alpha+\beta$ and by the similar vector of $l'$. A path that commutes with $d_l$ preserves this plane, and on it the determinant is $+1$ along the path. But $s_l$ reverses the first vector and fixes the second one, and its determinant is $-1$.

(ii) From $e^{i\pi A_l}=s_l$ the eigenvalues of $A_l$ are even integers on the space fixed by $s_l$, and odd integers on $\Pi_l$. The length is minimal if they are $0$ on the first and $\pm1$ on the second. By the symmetry $A_l$ commutes with $d_l$, that has different eigenvalues on the two lines of $\Pi_l$. Hence $A_l$ is diagonal on them. The rotations carry each link to any other, and they preserve $C$ and $W$, so that the signs are the same for all the links. Conversely, these four choices are symmetric.

(iii) The volume is preserved if the trace is zero. On $\Pi_l$ we have $s_l=-1$ and $s_{l'}=s_ld_l=-d_l$, and $\frac12(s_ls_{l'}-s_{l'})=\frac12 s_{l'}(s_l-1)$ is $d_l$ on $\Pi_l$ and zero on the space fixed by $s_l$. This is \eqref{H}. The circles $e^{itH_l}$ are the ones of \cite[Thm.~5]{C23}, where we proved that they generate \eqref{G}. The projectors are real matrices, and the conjugation of the coordinates of $W$ sends $e^{itP^W_l}$ to $e^{-itP^W_l}$. Thus it exchanges equal signs and opposite signs.

(iv) Now $A_l$ is any hermitian map of $\Pi_l$ with eigenvalues $1$ and $-1$. They are the unit sphere in the algebra $\mathfrak{su}(2)$ of the plane, multiplied by $i$. The groups $SU(2)$ of the six planes generate $SU(5)$ \cite[Prop.~7]{C23}.
\end{proof}

\begin{prop}[roads with an arrow]\label{prop:arrow}
Let us suppose instead that a road belongs to a link with an arrow, that the rotations carry the roads one into the other, and that the opposite arrow has the inverse road, i.e., $d_lA_ld_l=-A_l$.

\textup{(i)} For the tetrahedron the shortest roads form a circle of choices. All of them preserve the volume. Up to a constant phase between $C$ and $W$ they are the half turns of the real plane $\Pi_l$, and they generate $SO(5)$.

\textup{(ii)} For the icosahedron the shortest roads are exactly two, i.e., the half turns of the real plane of each pair in the two senses, and they generate $SO(5)$.

\textup{(iii)} No road of this type is respected by all the $24$ permutations.
\end{prop}
\begin{proof}
(i) As before $A_l$ has eigenvalues $\pm1$ on $\Pi_l$ and it is zero on the space fixed by $s_l$. It exchanges the two eigenlines of $d_l$, hence its trace is zero and it is given by one phase. Only the identity keeps an arrow, so that the phase can be chosen for one arrow, and it determines the others. A constant phase on $W$ commutes with the rotations, and it brings $iA_l$ to the real form $\pm(u_lw_l^T-w_lu_l^T)$, where $u_l$ and $w_l$ are unit vectors reversed by $s_l$ in $C$ and in $W$. Let $e_1,e_2,e_3$ be the basis \eqref{C}. For a couple of opposite links the vectors $u_l$ are $(e_b\pm e_c)/\sqrt2$, and $w_l$ is the same up to the sign. Hence the couple gives the rotations between $e_b,e_c$ and $w_l$. Each $e_b$ appears in two couples, with two independent vectors of $W$, and we have all the six rotations between $C$ and $W$. Their commutators give the rotations of $C$ and of $W$, i.e., the whole algebra $\mathfrak{so}(5)$.

(ii) The rotations that keep the arrow of a pair are the cycles of the other three points. They are rotations of the real plane by $120^\circ$, and what commutes with them is a combination of the identity and of the rotation by $90^\circ$. The rotations that invert the arrow are reflections of the plane. They fix the first one and change the sign of the second one, and only the second one remains. The six pairs of $\mathbb F_4$ give $\mathfrak{so}(5)$ by (i), and all the ten roads are real.

(iii) The mirror $s_{l'}$ keeps the arrow of $l$, and on $\Pi_l$ it is $-d_l$. Then $A_l$ commutes with $d_l$, and it cannot change sign.
\end{proof}

The proof of (iii) says something more. If we ask that the roads respect the $24$ permutations, i.e., the cube and all the symmetries of the crystal, the arrow disappears. This is an argument in favour of our assumption, but it does not remove it. A stronger one comes from matter. If matter is $\Lambda^{\rm even}V$, the group $SO(5)$ makes it equivalent to its conjugate, because each rotation in dimension five has an axis. Hence \emph{a chiral family excludes the arrow}, and then the volume follows from the anomaly with gravity \cite{C35}. In a gauge theory the variable of a link travelled in the opposite sense is the inverse one, and the two requests cannot be satisfied together. We choose the first one.

\begin{rem}[metric and volume]\label{rem:metric}
Up to a factor, the metrics of $U(V)$ that do not change under left and right products are given by $\mathrm{tr}A^2+c\,(\mathrm{tr}A)^2$ with $c>-\frac15$. In Theorem \ref{thm:road} we have $c=0$, and the four roads have the same length. For $c>0$ the two that preserve the volume are the shortest, and for $c<0$ the other two. Indeed, for the eigenvalues allowed in the proof the minimum of $\mathrm{tr}A^2$ is $2$, and the minimum of $\mathrm{tr}A^2-\frac15(\mathrm{tr}A)^2$ is $\frac65$, that is reached with equal signs.

If we ask only that each $A_l$ commutes with its $d_l$, the signs of the six links are independent. If the volume is preserved the group is the same, because $A_l$ and $-A_l$ give the same circle. If roads of the two types are present together, the group is $U(3)\times U(2)$.
\end{rem}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.8,>=stealth]
\shade[ball color=blue!12,opacity=.55] (0,0) circle(1.15);\draw[gray!70] (0,0) circle(1.15);\draw[gray!60] (0,0) ellipse(1.15 and .32);\draw[densely dashed,gray!80!black] (0,-1.6)--(0,1.6);\fill[red!75!black] (0,1.15) circle(.08) (0,-1.15) circle(.08);\node[right=3pt,font=\small] at (0,1.3) {$H_l$};\node[right=3pt,font=\small] at (0,-1.45) {$-H_l$};\draw[->,semithick] (-0.25,1.52) arc(200:510:.27 and .09);\node[font=\small,align=center] at (0,-2.3) {four points: one half turn,\\two roads stay in their place};
\shade[ball color=blue!12,opacity=.55] (6,0) circle(1.15);\draw[gray!70] (6,0) circle(1.15);\draw[gray!60] (6,0) ellipse(1.15 and .32);\draw[densely dashed,gray!80!black] (6,-1.6)--(6,1.6);\draw[->,semithick] (5.75,1.52) arc(200:510:.27 and .09);\draw[densely dashed,gray!80!black] (4.35,-.42)--(7.65,.42);\draw[->,semithick] (7.50,.18) arc(110:430:.09 and .25);\draw[gray!55] (6,0)--(7.081,0.109);\draw[gray!55] (6,0)--(5.119,0.206);\draw[gray!55] (6,0)--(5.800,-0.315);\node[font=\small,align=center] at (6,-2.3) {five points: six rotations,\\no road stays in its place};\end{tikzpicture}
\caption{\emph{The shortest roads from the identity to the mirror of one link, with the volume preserved, are the points of a sphere. The rotations that keep the link turn the sphere. On the left, the tetrahedron. On the right, the icosahedron. There some rotations exchange the two poles, that are the roads with an arrow of Proposition \ref{prop:arrow}.}}\label{fig:sph}
\end{figure}

In \cite{C23} we asked that the variable of a link preserves $C$ and $W$, that it preserves the volume, and that it fixes what the mirror fixes. Now the first condition comes from the symmetry without arrow and the third one from the length. The second one remains an assumption. The four roads give the same group up to an isomorphism, but not the same action on $V$. With equal signs the mean of the roads has the values $\frac13$ on $C$ and $\frac12$ on $W$, and if we build the matter of \cite{C23} from $V$ it has an anomaly \cite[Prop.~10]{C23}. We can remove the difference with the complex conjugation of $W$ alone, but this treats $C$ and $W$ as two spaces, while here $V$ is one. \emph{The rule becomes: go to the mirror by the shortest road that respects the solid, has no arrow and keeps the volume.} Also the complex numbers have a new role. With real numbers, and without arrow, the mirror cannot be reached with continuity. The theorem does not say that nature must allow the road.

Nothing changes if we use all the functions on the links and not only the ones with zero sum. The mirror moves the same plane, and the constant function remains fixed.

\begin{prop}[no road with fixed volume for the icosahedron]\label{prop:noroad}
Let us consider the ten exchanges on $\hat V$, and roads without arrow that are symmetric under the $60$ rotations of the icosahedron. The shortest ones are only $A_l=\pm P_l$, where $P_l$ is the projector on the plane reversed by the exchange. They do not preserve the volume, and they generate $U(5)$.
\end{prop}
\begin{proof}
Let $l=\{x,y\}$. The plane is made of the functions with $f\{x,z\}=-f\{y,z\}=r_z$, where $z$ is one of the other three points and $\sum_zr_z=0$, and zero on the other pairs. The rotations that keep $l$ are six. They permute the three points $z$ in all the ways, and the odd ones also exchange $x$ and $y$, i.e., they have one more sign. A cycle of the three points has two different eigenlines, and the odd rotations exchange them. Hence the plane is irreducible, and $A_l$ is $1$ or $-1$ on it, with the same sign for all the pairs. The trace is $\pm2$. The algebra $\mathfrak k$ generated by the $iP_l$ contains the one of the six links of $\mathbb F_4$, i.e., by Theorem \ref{thm:road} an algebra $\mathfrak{su}(3)\oplus\mathfrak{su}(2)\oplus\mathfrak u(1)$, and its invariant element $\sum_l P_l$ is $2$ on $C$ and $3$ on $W$. The ten exchanges do not preserve $C$ and $W$, hence $\mathfrak k$ contains an element with a part between $C$ and $W$. The operators between $C$ and $W$ are irreducible under the smaller algebra, also over the real numbers because $2\neq3$. Thus $\mathfrak k$ contains all of them, hence $\mathfrak{su}(5)$, and also an element with a trace different from zero.
\end{proof}

A picture of the two cases is in Fig.~\ref{fig:sph}. With five equivalent points there is no way to choose a road without arrow that preserves the volume. If one point is set apart, exactly two such roads remain in their place, i.e., one circle in its two senses. \emph{The choice of the point at infinity is what allows a road that keeps the volume and has no arrow.} This resembles the breaking of the $SU(5)$ of Georgi and Glashow \cite{GG} to the group \eqref{G}, but it is only a resemblance. We have no field that chooses the point.

\begin{prop}[five hypercharges]\label{prop:Y}
\textup{(i)} Let $D$ be the sum of the three double exchanges of $\mathbb F_4$ and $E$ the sum of the six exchanges, as operators on $V$. Then
\begin{equation}\label{Y} \sum_lH_l=D-\tfrac12E=6Y,\qquad Y=\mathrm{diag}\bigl(-\tfrac13,-\tfrac13,-\tfrac13,\tfrac12,\tfrac12\bigr), \end{equation}
i.e., the mean of the six roads is the hypercharge.

\textup{(ii)} On $\hat V$ each point $p$ of $X$, chosen as $\infty$, gives an operator $Y_p$ of this form. The sum of the five is zero, and $\mathrm{tr}\,Y_pY_{p'}=-\frac14\mathrm{tr}\,Y_p^2=-\frac5{24}$ for $p\neq p'$.
\end{prop}
\begin{proof}
(i) In the sum of \eqref{H} each double exchange appears twice, with the factor $\frac12$, and each exchange once. On $C$ a double exchange has trace $-1$ and an exchange has trace $1$, on $W$ they have traces $2$ and $0$. Since $D$ and $E$ commute with the permutations, they are the numbers $-1$ and $2$ on $C$, $3$ and $0$ on $W$. Then the sum is $-2$ on $C$ and $3$ on $W$.
(ii) The sum of the $Y_p$ commutes with the $60$ rotations, hence it is a number, and its trace is zero. The rotations send each pair of points to any other pair, thus the products have all the same trace, and $\mathrm{tr}\,Y_p\sum_{p'}Y_{p'}=0$ with $\mathrm{tr}\,Y_p^2=\frac39+\frac24=\frac56$.
\end{proof}

Hence the icosahedron has five hypercharges, that are in balance as the vertices of a regular simplex in dimension four. \emph{The hypercharge exists because one point is missing from the crystal.}

\section{The accounts}
What is simpler than in \cite{C23}? We put the two versions side by side. The new rule is shorter to say, but it is not weaker. It needs a scalar product on $V$ and a metric on $U(V)$, a road that arrives exactly to the mirror, and the absence of the arrow.

\begin{table}[ht]\centering\footnotesize
\begin{tabular}{@{}ll@{}}\toprule
in \cite{C23} & here\\\midrule
four kinds, i.e., classes of points & the four numbers of the only commutative quotient\\
neighbours differ by a proof on the holes & neighbours differ because a unit is not zero\\
two spaces, from points and from pairings & one space, the functions on the links with zero sum\\
the variable preserves $C$ and $W$ & the road respects the tetrahedron and has no arrow (assumed)\\
it fixes what the mirror fixes & the road is the shortest one\\
the complex numbers are assumed & the real numbers are excluded, if there is a road without arrow\\
the volume is assumed & still assumed, or replaced by another metric (Remark \ref{rem:metric})\\\bottomrule
\end{tabular}
\caption{\emph{What is simplified.}}\label{tab:cmp}
\end{table}

\begin{table}[ht]\centering\small
\begin{tabular}{lp{11.3cm}}\toprule
proved & the field as the only commutative quotient (Thm.~\ref{thm:field}); the symmetries as operations (Prop.~\ref{prop:sym}); colour and isospin as characters, and $q=4$ (Thm.~\ref{thm:char}); the five points and the dodecahedron (Thm.~\ref{thm:five}, \ref{thm:dod}); the shortest roads without arrow (Thm.~\ref{thm:road}, Prop.~\ref{prop:noroad}) and with an arrow (Prop.~\ref{prop:arrow}), and the role of the metric (Rem.~\ref{rem:metric}); the hypercharge (Prop.~\ref{prop:Y})\\[2pt]
known & the Hurwitz ring and its quotients \cite{Vo,DO}; $SL(2,\mathbb F_4)=A_5$; the icosians \cite{BE}; the splitting $5=3+2$ for the levels of an atom \cite{Be} and for the icosahedral group \cite{Wi1}; the group \eqref{G} and its place in $SU(5)$ \cite{BH}\\[2pt]
from \cite{C23} & the uniqueness of the four kinds, and the fact that the circles generate \eqref{G}\\[2pt]
assumed & each point of the crystal carries the functions on the six classes of links; a link can be travelled with continuity from the identity to its mirror, by the shortest symmetric road for the metric $\mathrm{tr}A^2$; \textbf{the road has no arrow; the volume is preserved} (or, instead of these two, matter is $\Lambda^{\rm even}V$, chiral and without anomalies \cite{C35}); the gauge principle, i.e., the variables of the forces take values in the whole group\\[2pt]
open & a reason for the assumptions on the links; matter and its handedness; a dynamics; all the numbers\\\bottomrule
\end{tabular}
\caption{\emph{The accounts of this work.}}\label{tab:led}
\end{table}

\emph{Why should matter carry the functions on the links?} We do not know. Around a point of the crystal it is a hypothesis, because only three classes of links leave from there. But around a hole all the six classes meet, they are the six coordinate planes, and in the action of \cite{C24} each particle is in a hole of the crystal of the stations \cite{C35}. So $V$ has a geometric place, but not yet a reason. The field tells us that the functions on the links are the natural place where the sum and the product appear together, and that only for four elements the numbers agree. This is an argument of beauty, and not a derivation. 

\emph{The families and the colour.} The three families are the numbers different from zero, and the three directions of the colour are the characters of the sum, that are labelled by the same numbers. Nevertheless they are different things. The permutations of the internal index can be undone with a gauge transformation, and the ones of the families cannot \cite[Thm.~12]{C23}.

\emph{What can refute it?} As in \cite{C23}, a free particle without colour and with a fractional electric charge would exclude the group \eqref{G}. The icosahedron adds no prediction. In particular we do not predict the bosons of $SU(5)$, since the roads that would give them do not respect the tetrahedron, or they have an arrow.

\section{Conclusions and future developments}
We asked if the four colours of the crystal can be summed and multiplied. They can, and in one way only. The sum and the product give the tetrahedron, the square gives the cube, and the inverse gives the icosahedron. The characters of the sum and of the product live together on the six links. Then the shortest roads to the mirrors, without arrow and with the volume kept, give the group of the known forces.

We find it beautiful that three solids and one field meet in the same five dimensions. The assumptions that remain are about the links, i.e., that matter feels them, that they can be travelled, and that a road has no arrow and keeps the volume.

We see three directions for a future work. The first one is an action where the shortest road is selected by the energy, that in a gauge theory on a crystal grows with the distance from the identity. It could also explain the volume through the sign of $c$ in Remark \ref{rem:metric}. The second one is a field with values in $\hat V$, or in the space of the five hypercharges, whose minimum chooses a point among five. The third one is the matter. One family is made of the exterior powers of $V$ \cite{BH,C22}, i.e., of the even sets of characters, and it would be definitely interesting to know if the product of the field has something to say about their masses in the action of \cite{C24}.

\subsection*{Reproducibility} The script \texttt{field\_v2.py} makes a numerical check of the main statements, i.e., the field and its symmetries, the characters, the five points and the cubes, the icosians, the roads without arrow (dimensions $12,12,24,25$) and with an arrow (dimension $10$ in the two cases), the metrics, the mixed case (dimension $13$), and the hypercharges.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}